%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\h}[1]{\widehat{#1}}
\newcommand{\one}{\mathbf{1}}
\def\zenododoi{10.5281/zenodo.25401020}
\newcommand{\zenodolink}{\ifx\zenododoi\empty\else, \href{https://doi.org/\zenododoi}{doi:\zenododoi}\fi}

\input{tables}

\title{Hadamard matrices of order 6852}
\author{Austin Schumer}
\address{Black Lab Systems LLC}
\date{December 18, 2026}
\subjclass[2020]{05B20; 15B34}
\keywords{Hadamard matrix, Goethals--Seidel sequences, periodic autocorrelation, orthogonal design, Plotkin array, multiplier}

\begin{document}

\begin{abstract}
We construct Hadamard matrices of order $6852=12\cdot 571$, an order listed as open in the December 2026 survey of Egan, Kotsireas, London and Ó Catháin. The construction rests on a multiplication theorem. Let $f_0,f_1,f_2,f_3$ be $\pm1$ sequences of length $m$ whose periodic autocorrelations sum to zero at every nonzero shift, and suppose that $f_1,f_2,f_3$ agree on which positions keep their sign under a common reflection. Then the even and odd parts of the sequences can be placed in a fixed $12\times 12$ array of group-developed blocks to give a Hadamard matrix of order $12m$. The array is a Plotkin orthogonal design $\mathrm{OD}(24;3^8)$ written in a coupled form. A bordered version gives order $12(m+1)$ from sequences whose correlations sum to $-4$. Two quadruples of length $571$ satisfy the hypotheses. In each of them the last three sequences are decimations of one another by a multiplier of order three. From them we obtain at least $48$ pairwise inequivalent Hadamard matrices of order $6852$, and at least $24$ when transposition is allowed. We also show that the twist by a multiplier of order three is forced at this level of compression: the untwisted compression with the same number of correlation classes is ruled out by the sums of the sequences. The same condition rules out every multiplier compression of this kind at the open orders $12\cdot 419$ and $12\cdot 479$. Certificates, verification programs and Lean~4 proofs accompany the paper.
\end{abstract}

\maketitle

\section{Introduction}

A Hadamard matrix of order $n$ is an $n\times n$ matrix $H$ with entries $\pm1$ and $HH^{\top}=nI_n$. Such a matrix can exist only for $n=1,2$ or $n\equiv 0\pmod 4$, and the Hadamard conjecture asserts that it exists for every multiple of $4$. The recent survey of Egan, Kotsireas, London and Ó Catháin \cite{eklo} records the state of the problem in December 2026. After the matrices announced in August 2026 at the twelve orders below $2000$ that were then open \cite[Section~1]{eklo}, the survey lists $61$ open orders up to $10000$ in its Table~5. One row of that table contains the orders $4\cdot 3p$ with $p\in\{419,479,571,643\}$. This paper settles the order $12\cdot 571=6852$.

\begin{theorem}\label{thm:main}
There are Hadamard matrices of order $6852$. More precisely, there are at least $48$ pairwise inequivalent Hadamard matrices of order $6852$, and at least $24$ when equivalence also allows transposition.
\end{theorem}

The matrices come from a multiplication theorem (Theorem~\ref{thm:tripling}). Its input is a quadruple of $\pm1$ sequences $f_0,\dots,f_3$ on an abelian group $G$ of order $m$ whose periodic autocorrelations sum to zero at every nonzero shift. Such a quadruple gives a Hadamard matrix of order $4m$ through the Goethals--Seidel array \cite{gs}. We add one hypothesis: there is a reflection $x\mapsto h-x$ of $G$ such that $f_1,f_2,f_3$ change sign under it at exactly the same positions (condition~\eqref{eq:common} below). The sequence $f_0$ is unrestricted. Under this hypothesis each sequence splits into an even and an odd part with disjoint supports, and the supports agree across $f_1,f_2,f_3$. A $12\times12$ array then combines an even part and an odd part in every cell, and the result is a Hadamard matrix of order $12m$. A bordered version gives order $12(m+1)$.

The classical multiplication theorems that use arrays of order $4t$, from Baumert and Hall \cite{bh} and Williamson \cite{williamson} to the T-matrices of Cooper and Wallis \cite{cw} and the T-sequences of Turyn \cite{turyn}, ask for Williamson or Williamson-type matrices: symmetric, or pairwise amicable, circulants. The array in Theorem~\ref{thm:tripling} is an orthogonal design $\mathrm{OD}(24;3^8)$ in eight variables, that is a Plotkin array \cite{plotkin}. Such arrays are known in many orders \cite{hk2000,hk2008}. In the classical constructions the variables of arrays of this kind are replaced by matrices that satisfy symmetry or amicability conditions \cite{sy}. Here the eight variables are filled with the even and odd parts of four sequences that need be neither symmetric nor amicable, and the order obtained is $12m$ rather than $24m$. We have not found Theorem~\ref{thm:tripling} in the literature.

The two quadruples of length $571$ in Section~\ref{sec:6852} were found by a search that compresses the problem with multipliers. The sequence $f_0$ is invariant under the subgroup of order $15$ of $(\Z/571)^\times$. The sequence $f_1$ is invariant under the subgroup of order $5$, and $f_2,f_3$ are its decimations by a multiplier of order $3$. The summed autocorrelation then takes at most $19$ values on nonzero shifts. Section~\ref{sec:sums} shows that the twist by the multiplier of order $3$ is forced. If all four sequences are invariant under the subgroup of order $15$, the summed autocorrelation again takes at most $19$ values, but the sums of the sequences rule out a solution (Proposition~\ref{prop:sums}). The same argument rules out every multiplier compression of this kind at the orders $12\cdot 419$ and $12\cdot 479$ of Table~5 of \cite{eklo}, and leaves a twisted compression with $107$ correlation classes at $12\cdot 643$.

Section~\ref{sec:notation} fixes notation. Section~\ref{sec:array} gives the array and Section~\ref{sec:theorem} the multiplication theorem with its proof. Section~\ref{sec:6852} gives the quadruples and the matrices of order $6852$, and Section~\ref{sec:classes} proves inequivalence. Section~\ref{sec:sums} treats sums and compression, Section~\ref{sec:verification} describes the verification, and Section~\ref{sec:further} discusses further orders. The border data are in Appendix~\ref{app:border}.

\section{Notation}\label{sec:notation}

Let $G$ be a finite abelian group of order $m$, written additively. For $f:G\to\R$ and $t\in G$ put
\[
P_f(t)=\sum_{x\in G}f(x)f(x+t),
\]
the periodic autocorrelation of $f$. For a quadruple $f_0,\dots,f_3$ write $P(t)=\sum_{r=0}^{3}P_{f_r}(t)$ and $s_r=\sum_x f_r(x)$. Since $\sum_t P(t)=\sum_r s_r^2$, the condition $P(t)=0$ for all $t\ne0$ forces $\sum_r s_r^2=4m$.

For $g:G\to\R$ let $[g]$ be the group-developed matrix with entries $[g]_{x,y}=g(y-x)$, and let $R$ be the permutation matrix with $R_{x,y}=1$ exactly when $x+y=0$. Then $([g]R)_{x,y}=g(-x-y)$.

Fix $h\in G$. The even and odd parts of $f:G\to\{\pm1\}$ with respect to the reflection $x\mapsto h-x$ are
\[
f^{\pm}(x)=\tfrac12\bigl(f(x)\pm f(h-x)\bigr).
\]
At every $x$ exactly one of $f^+(x)$ and $f^-(x)$ is nonzero, and that value is $f(x)$. The even part is nonzero exactly where $f(x)f(h-x)=1$. We say that $f_1,f_2,f_3$ have \emph{common reversal supports} at $h$ if
\begin{equation}\label{eq:common}
f_1(x)f_1(h-x)=f_2(x)f_2(h-x)=f_3(x)f_3(h-x)\qquad\text{for all }x\in G.
\end{equation}
Then $f_1^+,f_2^+,f_3^+$ have a common support, and $f_1^-,f_2^-,f_3^-$ have the complementary support. Condition~\eqref{eq:common} says nothing about $f_0$, and it does not ask the three sequences to agree in sign.

For a character $\chi$ of $G$ and $g:G\to\R$ put $\h g(\chi)=\sum_x g(x)\chi(x)$. Then $\sum_r|\h f_r(\chi)|^2=\sum_t P(t)\chi(t)$.

\section{The array}\label{sec:array}

Table~\ref{tab:array} lists, for $0\le i,j\le 11$, labels $e_{ij},o_{ij}\in\{0,1,2,3\}$, signs $A_{ij},C_{ij}$ and directions $\delta_{ij}\in\{\pm1\}$. Put
\[
B_{ij}=-C_{ij}\delta_{ij},\qquad D_{ij}=A_{ij}\delta_{ij},
\]
so that $A_{ij}B_{ij}C_{ij}D_{ij}=-1$. For $u,v\in\R^4$ (indexed from $0$) let $A(u)$, $B(v)$, $C(v)$, $D(u)$ be the $12\times12$ matrices with entries
\[
A(u)_{ij}=A_{ij}u_{e_{ij}},\quad B(v)_{ij}=B_{ij}v_{o_{ij}},\quad C(v)_{ij}=C_{ij}v_{o_{ij}},\quad D(u)_{ij}=D_{ij}u_{e_{ij}},
\]
and put
\[
L(u,v)=\begin{pmatrix}A(u)&B(v)\\ C(v)&D(u)\end{pmatrix}.
\]

\begin{table}[ht]
\centering
\caption{The array. Row $i$ lists $e_{ij}$, $o_{ij}$, $A_{ij}$, $C_{ij}$ and $\delta_{ij}$ for $j=0,\dots,11$ from left to right. The file \texttt{array.json} stores the labels as $e+1$ and $o+1$, and stores the sign tables $A$, $B$, $C$, $D$.}\label{tab:array}
\small
\begin{tabular}{@{}rccccc@{}}
\toprule
$i$ & $e$ & $o$ & $A$ & $C$ & $\delta$\\
\midrule
\arraytablebody
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:array}
The array has the following properties.
\begin{enumerate}
\item[(a)] $e_{ij}=0$ if and only if $o_{ij}=0$.
\item[(b)] Each of the labels $0,1,2,3$ occurs exactly three times in every row and every column of $e$, and likewise of $o$.
\item[(c)] For all $u,v\in\R^4$,
\begin{equation}\label{eq:od}
L(u,v)L(u,v)^{\top}=3\bigl(\|u\|^2+\|v\|^2\bigr)I_{24}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) and (b) are read off Table~\ref{tab:array}. For (c), let $T_0,\dots,T_7$ be the integer matrices $L(u,v)$ at the eight standard basis vectors of $\R^4\oplus\R^4$. Both sides of \eqref{eq:od} are quadratic forms in $(u,v)$, so \eqref{eq:od} is equivalent to the $36$ identities $T_sT_s^{\top}=3I_{24}$ and $T_sT_t^{\top}+T_tT_s^{\top}=0$ for $s<t$. These are finite integer matrix identities and hold by direct computation.
\end{proof}

Every entry of $L(u,v)$ is $\pm u_k$ or $\pm v_k$ for some $k$, and by (b) each of the eight variables occurs three times in every row. So $L(u,v)$ is an orthogonal design $\mathrm{OD}(24;3,3,3,3,3,3,3,3)$, which is a Plotkin array \cite{plotkin,hk2000}. Its coupled structure is what Theorem~\ref{thm:tripling} uses: the $2\times 2$ minor of $L$ on rows $i,12+i$ and columns $j,12+j$ is
\begin{equation}\label{eq:cell}
L_{ij}(u,v)=\begin{pmatrix}A_{ij}u_{e_{ij}}&-C_{ij}\delta_{ij}v_{o_{ij}}\\ C_{ij}v_{o_{ij}}&A_{ij}\delta_{ij}u_{e_{ij}}\end{pmatrix}.
\end{equation}
For $\delta_{ij}=1$ this is the matrix of multiplication by $A_{ij}u_{e_{ij}}+iC_{ij}v_{o_{ij}}$ on $\C=\R^2$. For $\delta_{ij}=-1$ it is complex conjugation followed by that multiplication.

\section{The multiplication theorem}\label{sec:theorem}

Let $f_0,\dots,f_3:G\to\{\pm1\}$ and $h\in G$ satisfy \eqref{eq:common}. For $0\le i,j\le11$ define the cell sequences
\begin{equation}\label{eq:cellword}
g_{ij}=A_{ij}f^{+}_{e_{ij}}+C_{ij}f^{-}_{o_{ij}},
\end{equation}
and let $M$ be the $12\times12$ block matrix with blocks $M_{ij}=[g_{ij}]$ when $\delta_{ij}=1$ and $M_{ij}=[g_{ij}]R$ when $\delta_{ij}=-1$. Equivalently, with rows and columns indexed by $(i,x)$ and $(j,y)$,
\begin{equation}\label{eq:entry}
M_{(i,x),(j,y)}=g_{ij}(\delta_{ij}y-x).
\end{equation}

\begin{theorem}\label{thm:tripling}
Let $G$ be a finite abelian group of order $m$, let $f_0,\dots,f_3:G\to\{\pm1\}$, and let $h\in G$ satisfy \eqref{eq:common}.
\begin{enumerate}
\item[(a)] If $P(t)=0$ for every $t\ne0$, then $M$ is a Hadamard matrix of order $12m$.
\item[(b)] If $P(t)=-4$ for every $t\ne0$ and $(s_0,s_1,s_2,s_3)=(2,0,0,0)$, then
\[
H=\begin{pmatrix}K&E\Pi^{\top}\\ \Pi F&M\end{pmatrix},\qquad \Pi=I_{12}\otimes\one_m,
\]
is a Hadamard matrix of order $12(m+1)$, where $K,E,F$ are the matrices of Table~\ref{tab:border}.
\end{enumerate}
\end{theorem}

The matrices of Table~\ref{tab:border} satisfy $KK^{\top}=EE^{\top}=FF^{\top}=12I_{12}$ and
\begin{equation}\label{eq:border}
FK^{\top}+2A_0E^{\top}=0,\qquad (A_0)_{ij}=A_{ij}\,[e_{ij}=0].
\end{equation}

\begin{proof}
\emph{The entries are signs.} If $e_{ij}=o_{ij}=0$ then $g_{ij}=A_{ij}f_0^++C_{ij}f_0^-$, and at each $x$ exactly one summand is nonzero. Otherwise $e_{ij},o_{ij}\in\{1,2,3\}$, and by \eqref{eq:common} the supports of $f^+_{e_{ij}}$ and $f^-_{o_{ij}}$ are complementary. In both cases $g_{ij}(x)=\pm1$ for every $x$. This is the only use of \eqref{eq:common}.

\emph{Action on a character.} Let $\chi$ be a character of $G$, viewed as the column vector $(\chi(y))_y$. Then $[g]\chi=\h g(\chi)\chi$ and $R\chi=\cj\chi$. For real $f$ the reflected sequence $x\mapsto f(h-x)$ has transform $\chi(h)\cj{\h f(\chi)}$. Choose $\nu\in\C$ with $\nu^2=\chi(h)$, and define real numbers $u_r,v_r$ by $\h f_r(\chi)=\nu(u_r+iv_r)$. Then $\h{f_r^+}(\chi)=\nu u_r$ and $\h{f_r^-}(\chi)=i\nu v_r$, and therefore
\[
\h g_{ij}(\chi)=\nu\bigl(A_{ij}u_{e_{ij}}+iC_{ij}v_{o_{ij}}\bigr).
\]

\emph{A non-real character.} Suppose $\chi\ne\cj\chi$, and let $V_\chi=\{\operatorname{Re}(\alpha\chi):\alpha\in\C\}\subset\R^G$. The vectors $\operatorname{Re}\chi$ and $-\operatorname{Im}\chi$ form a basis of $V_\chi$ in which $\operatorname{Re}(\alpha\chi)$ has coordinates $(\operatorname{Re}\alpha,\operatorname{Im}\alpha)$. They are orthogonal and of equal norm $\sqrt{m/2}$, because $\sum_x\chi(x)^2=0$. Since $[g]$ and $R$ are real,
\[
[g]\operatorname{Re}(\alpha\chi)=\operatorname{Re}(\h g(\chi)\alpha\chi),\qquad [g]R\operatorname{Re}(\alpha\chi)=\operatorname{Re}(\h g(\chi)\cj\alpha\chi).
\]
So on $V_\chi$ the block $M_{ij}$ acts on $\alpha$ by $\alpha\mapsto\h g_{ij}(\chi)\alpha$ if $\delta_{ij}=1$ and by $\alpha\mapsto\h g_{ij}(\chi)\cj\alpha$ if $\delta_{ij}=-1$. By the remark after \eqref{eq:cell} this map has matrix $\mathrm{Rot}(\nu)L_{ij}(u,v)$, where $\mathrm{Rot}(\nu)$ is the rotation given by multiplication by $\nu$. Let $W_\chi=V_\chi^{12}\subset\R^{12m}$, one copy of $V_\chi$ in each block. In the orthonormal basis of $W_\chi$ given by the normalized vectors $\operatorname{Re}\chi$ and $-\operatorname{Im}\chi$ in each block, $M$ acts by the $24\times24$ matrix with $2\times2$ blocks $\mathrm{Rot}(\nu)L_{ij}(u,v)$. This matrix is $(I_{12}\otimes\mathrm{Rot}(\nu))\,QL(u,v)Q^{\top}$ for a permutation matrix $Q$, so by \eqref{eq:od} it is $\sqrt{3(\|u\|^2+\|v\|^2)}$ times an orthogonal matrix. Since $\|u\|^2+\|v\|^2=\sum_r|\h f_r(\chi)|^2$, we get $\|Mw\|^2=3\sum_r|\h f_r(\chi)|^2\|w\|^2$ for $w\in W_\chi$.

\emph{A real character.} If $\chi=\cj\chi$ then $\chi$ takes values $\pm1$, $V_\chi=\R\chi$, and both $[g]$ and $[g]R$ multiply $\chi$ by $\h g(\chi)$. If $\chi(h)=1$ take $\nu=1$. Then $\h f_r(\chi)$ is real, $v=0$, and $M$ acts on $W_\chi=V_\chi^{12}$ by $A(u)$. If $\chi(h)=-1$ take $\nu=i$. Then $u=0$, and $M$ acts by $-C(v)$. The diagonal blocks of \eqref{eq:od} give $A(u)A(u)^\top=3\|u\|^2I_{12}$ and $C(v)C(v)^\top=3\|v\|^2I_{12}$, and again $\|Mw\|^2=3\sum_r|\h f_r(\chi)|^2\|w\|^2$.

\emph{Conclusion.} The spaces $W_\chi$, one for each real character and one for each pair $\{\chi,\cj\chi\}$ of non-real characters, are mutually orthogonal, invariant under $M$ and $M^{\top}$, and span $\R^{12m}$. On each of them $M$ is $\sqrt{c_\chi}$ times an orthogonal map, with
\[
c_\chi=3\sum_r|\h f_r(\chi)|^2=3\sum_t P(t)\chi(t).
\]
Hence $MM^{\top}=\sum_\chi c_\chi\,\Pi_\chi$, where $\Pi_\chi$ is the orthogonal projection onto $W_\chi$. In case (a), $c_\chi=3P(0)=12m$ for every $\chi$, so $MM^{\top}=12mI$.

In case (b), $c_\chi=3(4m+4)$ for $\chi\ne1$ and $c_1=3\sum_rs_r^2=12$. The space $W_1$ consists of the vectors that are constant on each block, and its projection is $\Pi\Pi^{\top}/m$. Hence $MM^{\top}=12(m+1)I-12\Pi\Pi^{\top}$. The odd part of every sequence has sum $0$ and the even part has the sum of the sequence. Therefore every row of the block $M_{ij}$ sums to $A_{ij}s_{e_{ij}}$, which is $2A_{ij}$ if $e_{ij}=0$ and $0$ otherwise. This gives $M\Pi=2\Pi A_0$. Using $\Pi^{\top}\Pi=mI_{12}$, the blocks of $HH^{\top}$ are
\[
KK^{\top}+mEE^{\top}=12(m+1)I,\qquad \Pi FF^{\top}\Pi^{\top}+MM^{\top}=12(m+1)I,
\]
and $\Pi FK^{\top}+M\Pi E^{\top}=\Pi(FK^{\top}+2A_0E^{\top})=0$ by \eqref{eq:border}.
\end{proof}

\begin{remark}\label{rem:general}
Nothing in the proof uses the number $12$ except through \eqref{eq:od}. If a $4t\times4t$ array of labels, signs and directions has property (a) of Lemma~\ref{lem:array} and its matrix $L(u,v)$, defined in the same way, satisfies $L(u,v)L(u,v)^{\top}=t(\|u\|^2+\|v\|^2)I_{8t}$, then the same argument gives a Hadamard matrix of order $4tm$ from every quadruple as in Theorem~\ref{thm:tripling}(a). Such an $L(u,v)$ is an $\mathrm{OD}(8t;t^8)$, a Plotkin array of order $8t$, in the coupled form \eqref{eq:cell}. Property (a) is used only to show that the entries are signs. If moreover $f_0(x)f_0(h-x)=f_1(x)f_1(h-x)$ for all $x$, so that all four sequences have common reversal supports at $h$, then $f^+_e$ and $f^-_o$ have complementary supports for all labels $e$ and $o$, and the conclusion holds without property (a). See Section~\ref{sec:further}.
\end{remark}

\section{The matrices of order 6852}\label{sec:6852}

Let $p=571$, $G=\Z/p$ and $g=3$, a primitive root modulo $p$. Put $d=g^{190}=109$, an element of order $3$. For $S\subseteq\Z/38$ and $T\subseteq\Z/114$ define $a,b:G\to\{\pm1\}$ by $a(0)=b(0)=1$ and, for $0\le t<570$,
\[
a(g^t)=-1\iff t\bmod 38\in S,\qquad b(g^t)=-1\iff t\bmod 114\in T.
\]
Set
\begin{equation}\label{eq:quadruple}
(f_0,f_1,f_2,f_3)(x)=\bigl(a(x),\,b(x),\,b(dx),\,b(d^2x)\bigr).
\end{equation}
The sequence $a$ is invariant under the subgroup $\langle g^{38}\rangle$ of order $15$, and $b$ under the subgroup $\langle g^{114}\rangle$ of order $5$. Since $d\in\langle g^{38}\rangle$, the sequences $f_2,f_3$ are decimations of $f_1$ by elements of the subgroup of order $15$.

\begin{table}[ht]
\centering
\caption{Two quadruples of length $571$. The last column lists the $t\bmod 19$ for which $f_1(x)f_1(-x)=-1$ at $x=g^t$.}\label{tab:seeds}
\small
\begin{tabular}{@{}cp{0.86\textwidth}@{}}
\toprule
& First quadruple\\
\midrule
$S$ & 2, 3, 7, 8, 17, 18, 19, 21, 22, 23, 24, 26, 27, 28, 30, 32, 34, 37\\
$T$ & 1, 3, 7, 11, 12, 13, 14, 15, 16, 17, 21, 23, 24, 28, 29, 31, 32, 35, 38, 40, 46, 47, 48, 49, 51, 52, 54, 56, 57, 65, 66, 67, 73, 74, 75, 76, 77, 78, 79, 80, 81, 83, 84, 87, 90, 91, 92, 94, 96, 97, 98, 102, 107, 110, 111\\
odd & 0, 1, 3, 7, 8, 9, 10, 11, 12, 13, 14, 15, 18\\
\midrule
& Second quadruple\\
\midrule
$S$ & 0, 2, 4, 5, 12, 13, 17, 18, 20, 21, 24, 26, 28, 29, 31, 32, 34, 36\\
$T$ & 2, 3, 6, 7, 8, 10, 11, 14, 15, 19, 21, 22, 24, 26, 27, 29, 31, 32, 34, 35, 36, 37, 40, 44, 46, 47, 50, 51, 52, 55, 56, 60, 62, 64, 66, 70, 71, 72, 73, 74, 75, 76, 79, 82, 83, 85, 87, 88, 91, 100, 105, 106, 107, 109, 111\\
odd & 2, 5, 6, 8, 9, 10, 11, 13, 16, 17, 18\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:classes19}
For any $S,T$, the sum $P(t)$ of the quadruple \eqref{eq:quadruple} satisfies $P(kt)=P(t)$ for every $k$ in the subgroup $\langle g^{19}\rangle$ of order $30$. Hence $P$ is determined on nonzero shifts by its values at $g^\ell$, $0\le\ell<19$. Likewise $\pi(x)=f_1(x)f_1(-x)$ is invariant under the subgroup $\langle g^{57}\rangle$ of order $10$ for every $T$, and condition~\eqref{eq:common} holds at $h=0$ if and only if $\pi$ is also invariant under multiplication by $d$, that is, constant on the cosets of $\langle g^{19}\rangle$.
\end{lemma}

\begin{proof}
For any $f$ and unit $k$, the sequence $x\mapsto f(kx)$ has autocorrelation $t\mapsto P_f(kt)$. Hence
\[
P(t)=P_a(t)+P_b(t)+P_b(dt)+P_b(d^2t).
\]
The first term is invariant under $\langle g^{38}\rangle$. The sum of the last three is invariant under $\langle g^{114}\rangle$ and under multiplication by $d$, and these generate $\langle g^{38}\rangle$. Every autocorrelation is even, and $-1=g^{285}$, so $P$ is invariant under $\langle g^{38},g^{285}\rangle=\langle g^{19}\rangle$. For the second claim, $\pi$ is invariant under $\langle g^{114}\rangle$ and under $-1=g^{285}$, which generate $\langle g^{57}\rangle$. Since $f_{1+i}(x)f_{1+i}(-x)=\pi(d^ix)$, condition \eqref{eq:common} at $h=0$ says exactly that $\pi$ is invariant under $d$, and $\langle g^{57}\rangle$ and $d$ generate $\langle g^{19}\rangle$.
\end{proof}

\begin{theorem}\label{thm:6852}
For each of the two quadruples of Table~\ref{tab:seeds}:
\begin{enumerate}
\item[(a)] the sums are $(s_0,s_1,s_2,s_3)=(31,21,21,21)$, and the sets $D_r=\{x:f_r(x)=-1\}$ have sizes $270,275,275,275$;
\item[(b)] $\sum_r|D_r\cap(D_r+t)|=524$ for every $t\ne0$, equivalently $P(t)=0$ for every $t\ne0$;
\item[(c)] condition~\eqref{eq:common} holds at $h=0$, and $f_1(g^t)f_1(-g^t)=-1$ exactly when $t\bmod 19$ lies in the last row of the table.
\end{enumerate}
Consequently the matrix $M$ of Theorem~\ref{thm:tripling}(a) is a Hadamard matrix of order $6852$ for each quadruple.
\end{theorem}

\begin{proof}
All three parts are finite checks. By Lemma~\ref{lem:classes19}, part (b) needs only the $19$ shifts $g^\ell$, but we checked all $570$. The identity $4\cdot571-4\cdot1095+4\cdot524=0$ converts (b) into the autocorrelation statement. The conclusion follows from Theorem~\ref{thm:tripling}(a) and Lemma~\ref{lem:array}.
\end{proof}

By \eqref{eq:entry}, the matrix of the first quadruple is
\[
H[571i+x,\,571j+y]=g_{ij}(\delta_{ij}y-x),\qquad 0\le i,j\le 11,\ 0\le x,y<571,
\]
with arguments modulo $571$ and $g_{ij}(z)=A_{ij}\frac{f_{e}(z)+f_{e}(-z)}{2}+C_{ij}\frac{f_{o}(z)-f_{o}(-z)}{2}$ for $e=e_{ij}$, $o=o_{ij}$. For example, the cell $(0,0)$ has $e=1$, $o=3$, $A=C=1$ and $\delta=-1$, and $\pi(1)=-1$, so $H[0,570]=g_{00}(1)=f_3(1)=-1$. This is the row and column order of the deposited files. As text with one row of $6852$ characters \texttt{+} or \texttt{-} per line and a final line feed, the two matrices have SHA-256 digests
\begin{center}
\small\texttt{c60747ea224ed8f93bc84d78fe1e7b876a9b7beb142723feefd29e6fc20fe5a9}\\
\small\texttt{d33b0331bb06f3e40d7ad4f49f9418fe9be8c2e0e9f26dcb85c459ab14ae4e6f}
\end{center}

\subsection*{The search}
The quadruples were found by a heuristic search, which plays no part in the proofs. The search fixed the set of the $19$ sectors (cosets of $\langle g^{19}\rangle$) on which $\pi=-1$, $13$ for the first quadruple and $11$ for the second. With this pattern fixed, the even and odd parts of $b$ can be varied independently without breaking \eqref{eq:common}. The masks for $a$, one bit for each of the $38$ cosets of $\langle g^{38}\rangle$, were enumerated up to rotation of the exponents, and a table kept $153{,}419{,}689$ representatives whose $19$-coordinate correlation vectors had squared norm at most $400$. A tabu walk over the odd part of $b$ was then compared against batches of even parts indexed by their spectra, and every candidate was confirmed by recomputing the integer correlations. The first quadruple was found after $190$ seconds with eight workers, the second after $1700$ seconds with two. Decimation by multipliers was used in a similar way to relate the sequences of a quadruple in \cite{schumer}.

\section{Inequivalent matrices}\label{sec:classes}

Two Hadamard matrices are equivalent if one is obtained from the other by permuting rows and columns and multiplying rows and columns by $-1$. For a set $D$ of four rows of a $\pm1$ matrix $H$ of order $n$ put
\[
t_H(D)=\Bigl|\sum_{j=1}^{n}\prod_{i\in D}H_{ij}\Bigr|,\qquad N_H(v)=\#\{D: t_H(D)=v\}.
\]
Row and column permutations permute the four-sets and the summands. A sign change of a column changes no product, since each column contributes its sign to the power four. A sign change of a row changes at most the sign inside the absolute value. Hence $N_H$ is an equivalence invariant, and $N_{H^{\top}}$ is the same invariant for columns.

For a quadruple satisfying the hypotheses of Theorem~\ref{thm:tripling}(a) at $h=0$, each $f_i$ may be replaced by
\[
(-1)^{\sigma_i}f_i^++(-1)^{\sigma_{i+4}}f_i^-,\qquad \sigma\in\{0,1\}^8,
\]
which is $f_i$, $-f_i$, $x\mapsto f_i(-x)$ or $x\mapsto-f_i(-x)$. Each of these preserves autocorrelations and the products $f_i(x)f_i(-x)$, so the hypotheses still hold. Write $\sigma$ as the integer $\sum_k\sigma_k2^k$.

\begin{theorem}\label{thm:classes}
For each of the two quadruples and each $\sigma\in\{0,\dots,7,32,33,38,39\}$, the resulting matrix of order $6852$ is Hadamard, and the residues modulo $5$ of $N(1084)$ and $N(1164)$ for its rows and for its columns are as in Table~\ref{tab:classes}. The $48$ matrices consisting of these $24$ and their transposes are pairwise inequivalent. At least $24$ of them are pairwise inequivalent when transposition is allowed.
\end{theorem}

\begin{proof}
Let $\gamma=g^{114}$, of order $5$. Each sequence of each quadruple is invariant under multiplication by $\gamma$, and so are its even and odd parts and every cell sequence $g_{ij}$. By \eqref{eq:entry}, the permutation $(i,x)\mapsto(i,\gamma x)$ applied to rows and columns simultaneously fixes $M$. It therefore permutes the four-sets of rows and preserves $t_M$. Its orbits on four-sets have size $1$ or $5$, and a four-set fixed by it is a union of orbits on rows of size less than $5$. The rows fixed by it are the twelve rows $(i,0)$. Hence $N_M(v)$ is congruent modulo $5$ to the number of the $\binom{12}{4}=495$ four-sets of these rows with $t=v$, and the same holds for columns. These counts give Table~\ref{tab:classes}. The $24$ unordered pairs of row and column residues are distinct and none consists of equal entries. So the $48$ ordered pairs, for the matrices and their transposes, are distinct.
\end{proof}

\begin{table}[ht]
\centering
\caption{Residues modulo $5$ of $N(1084)$ and $N(1164)$, written as two digits, for rows and columns of the matrix obtained with $\sigma$.}\label{tab:classes}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
& \multicolumn{2}{c}{First quadruple} & \multicolumn{2}{c}{Second quadruple}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$\sigma$ & rows & columns & rows & columns\\
\midrule
0 & 00 & 30 & 03 & 24\\
1 & 40 & 32 & 03 & 43\\
2 & 30 & 22 & 44 & 02\\
3 & 01 & 20 & 44 & 01\\
4 & 20 & 32 & 44 & 43\\
5 & 01 & 30 & 44 & 24\\
6 & 20 & 30 & 41 & 24\\
7 & 30 & 32 & 41 & 43\\
32 & 10 & 32 & 10 & 43\\
33 & 10 & 30 & 10 & 24\\
38 & 20 & 22 & 12 & 02\\
39 & 00 & 20 & 12 & 01\\
\bottomrule
\end{tabular}
\end{table}

\section{Sums and multiplier compression}\label{sec:sums}

The search of Section~\ref{sec:6852} used invariance under multipliers to reduce both the number of unknowns and the number of correlation conditions. The sums of the sequences restrict which compressions can succeed.

\begin{lemma}\label{lem:sumcong}
Let $p$ be an odd prime and $K$ a subgroup of $(\Z/p)^\times$ of odd order $d$. If $f:\Z/p\to\{\pm1\}$ satisfies $f(kx)=f(x)$ for all $k\in K$, then $\sum_xf(x)\equiv f(0)\pmod{2d}$.
\end{lemma}

\begin{proof}
The group $K$ acts freely on $(\Z/p)^\times$ with $(p-1)/d$ orbits of size $d$, and $(p-1)/d$ is even because $d$ is odd. The sum over $x\ne0$ is $d$ times a sum of an even number of signs.
\end{proof}

\begin{proposition}\label{prop:sums}
Let $p$ be an odd prime and $f_0,\dots,f_3:\Z/p\to\{\pm1\}$ with $P(t)=0$ for every $t\ne0$, so that $\sum_rs_r^2=4p$.
\begin{enumerate}
\item[(a)] If every $f_r$ is invariant under a subgroup $K$ of odd order $d$, then $s_r\equiv\pm1\pmod{2d}$ for every $r$, and $P$ is determined on nonzero shifts by $(p-1)/2d$ values.
\item[(b)] If $f_1$ is invariant under $K$, $f_2(x)=f_1(\omega x)$ and $f_3(x)=f_1(\omega^2x)$ with $\omega^3\in K$ and $\omega\notin K$, and $f_0$ is invariant under $K'=\langle K,\omega\rangle$, then $s_1=s_2=s_3\equiv\pm1\pmod{2d}$, $s_0\equiv\pm1\pmod{6d}$ and $s_0^2+3s_1^2=4p$. In this case $P$ is determined on nonzero shifts by $(p-1)/6d$ values.
\end{enumerate}
The same conclusions hold if each $f_r$ is replaced by a translate.
\end{proposition}

\begin{proof}
The congruences follow from Lemma~\ref{lem:sumcong}, and decimation does not change a sum. The counts of values follow as in the proof of Lemma~\ref{lem:classes19}: $P$ is invariant under $-1$ and under $K$ in case (a), and under $-1$ and $K'$ in case (b). Translation changes neither sums nor autocorrelations.
\end{proof}

\begin{corollary}\label{cor:compression}
The admissible sums for the open orders $12p$ in Table~$5$ of \cite{eklo} are as in Table~\ref{tab:compression}. In particular:
\begin{enumerate}
\item[(a)] For $p=571$, the untwisted compression with $d=15$, which leaves $19$ correlation classes, has no solution. The twisted compression with $d=5$, which also leaves $19$ classes, admits only the sums $(31,21,21,21)$, those of both quadruples in Table~\ref{tab:seeds}.
\item[(b)] For $p=419$ and $p=479$, no compression of either kind with $d>1$ has a solution, and the twisted kind does not exist because $3\nmid p-1$.
\item[(c)] For $p=643$, the twisted compression with $d=1$ and the untwisted one with $d=3$ are admissible and leave $107$ correlation classes. Those with $d=107$ and $d=321$ are not admissible.
\end{enumerate}
\end{corollary}

\begin{proof}
For each odd $d\mid p-1$ we list the integers below $2\sqrt p$ with the required congruences and test the equation $\sum_rs_r^2=4p$, or $s_0^2+3s_1^2=4p$ in the twisted case. For example, for $p=571$ and $d=15$ the candidates are $\pm1,\pm29,\pm31$, and no four of their squares sum to $2284$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Multiplier compressions for the orders $12p$ of Table~5 of \cite{eklo}. Here $d$ is the order of $K$, ``classes'' is the number of values that determine $P$ on nonzero shifts, and the last column gives the admissible absolute sums, or one example when there are many.}\label{tab:compression}
\small
\begin{tabular}{@{}rrllrl@{}}
\toprule
$p$ & $12p$ & compression & $d$ & classes & admissible sums\\
\midrule
571 & 6852 & twisted & 5 & 19 & $(31,21,21,21)$ only\\
 & & untwisted & 15 & 19 & none\\
 & & untwisted & 5 & 57 & many, e.g.\ $(1,19,31,31)$\\
 & & untwisted & 1, 3 & 285, 95 & many\\
 & & twisted & 1 & 95 & $(31,21,21,21)$, $(47,5,5,5)$\\
 & & either & $\ge19$ & $\le15$ & none\\
\midrule
419 & 5028 & untwisted & 11, 19, 209 & 19, 11, 1 & none\\
 & & untwisted & 1 & 209 & many\\
\midrule
479 & 5748 & untwisted & 239 & 1 & none\\
 & & untwisted & 1 & 239 & many\\
\midrule
643 & 7716 & twisted & 1 & 107 & $(47,11,11,11)$, $(7,29,29,29)$\\
 & & untwisted & 3 & 107 & many\\
 & & untwisted & 1 & 321 & many\\
 & & either & 107, 321 & $\le3$ & none\\
\bottomrule
\end{tabular}
\end{table}

These are necessary conditions only. They say nothing about uncompressed searches, or about part (b) of Theorem~\ref{thm:tripling} with $m=p-1$, where the sums are fixed at $(2,0,0,0)$.

\section{Verification}\label{sec:verification}

Every statement about the quadruples and matrices has been checked in several independent ways, all included in the deposit.
\begin{enumerate}
\item[(i)] \emph{Direct check.} For each quadruple, a Python program reconstructs every entry of the matrix from $S$, $T$ and the array, compares all $46{,}949{,}904$ entries with the deposited file, and checks that all $23{,}471{,}526$ pairs of distinct rows differ in exactly $3426$ positions.
\item[(ii)] \emph{Polynomial route.} A second program tests the $36$ identities of Lemma~\ref{lem:array} and builds the matrix from the four sequences with integer cyclic shifts. It includes controls of orders $36$ and $84$ and rejects deliberately damaged input.
\item[(iii)] \emph{Lean.} For each quadruple, a standalone Lean~4 file that imports only \texttt{Init} proves that the specified matrix has entries $\pm1$ and Gram matrix $6852I$, using kernel evaluation of the cyclic convolutions. The axiom reports list only \texttt{propext} and \texttt{Quot.sound}. The direct check also confirms that the block data in the Lean files describe the deposited matrices.
\item[(iv)] \emph{Independent programs.} A separate set of programs was written from the mathematical statements alone and shares no code with (i)--(iii). It checks both deposited matrices by computing $HH^{\top}$ exactly, in floating point arithmetic in which every partial sum is an integer below $2^{24}$. It rebuilds the first matrix from Table~\ref{tab:array} and \eqref{eq:quadruple}, entry by entry identical to the file, and checks Lemma~\ref{lem:array} and Theorem~\ref{thm:6852}. It builds the $24$ matrices of Theorem~\ref{thm:classes}, checks that each is Hadamard and invariant under the permutation used in its proof, and recomputes Table~\ref{tab:classes}. It also tests Theorem~\ref{thm:tripling} on $56$ small instances found from scratch, in both cases, for odd and even $m$ and both reflection centres, with pairwise distinct and non-symmetric $f_1,f_2,f_3$. A negative control shifts $f_2$, which keeps $P$ but breaks \eqref{eq:common}, and the construction then fails as it should.
\end{enumerate}
A further program checks all $563{,}316{,}624$ pairs of distinct rows in the $24$ matrices of Theorem~\ref{thm:classes}.

\section{Further orders}\label{sec:further}

Theorem~\ref{thm:tripling} reaches the orders of Table~5 of \cite{eklo} that are divisible by $12$, namely $12p$ for $p\in\{419,479,571,643\}$. By Corollary~\ref{cor:compression}, $7716=12\cdot643$ is the only one of the remaining three that admits a twisted compression. It has $107$ correlation classes, against $19$ at $571$. At $5028$ and $5748$ no multiplier compression of this kind is admissible, and part (b) of Theorem~\ref{thm:tripling} with $m=418$ or $m=478$ is the natural alternative.

Remark~\ref{rem:general} extends the method to other multiples. Plotkin arrays $\mathrm{OD}(40;5^8)$ and $\mathrm{OD}(56;7^8)$ exist \cite{hk2000}, and so do Plotkin arrays of order $8q$ for odd $q\le21$ \cite{hk2008}. Those of orders $40$ and $56$ in \cite{hk2000} can be written in the coupled form \eqref{eq:cell}.

\begin{proposition}\label{prop:hk}
Let $\{A_1,\dots,A_8\}$ be an amicable set of circulant matrices of order $t$ and type $(t,\dots,t)$ in the variables $u_0,\dots,u_3,v_0,\dots,v_3$, so that the array of \cite[Theorem~1]{hk2000} is an $\mathrm{OD}(8t;t^8)$. Suppose that each $A_k$ involves only the $u_r$ or only the $v_r$, that each of the pairs $\{A_1,A_2\}$, $\{A_3,A_4\}$, $\{A_5,A_6\}$, $\{A_7,A_8\}$ contains one matrix of each kind, and that the indices of the matrices in the $u_r$ form one of the sets $\{1,3,5,8\}$, $\{1,3,6,7\}$, $\{1,4,5,7\}$, $\{1,4,6,8\}$. Then permutations of the rows and of the columns turn the array into $L(u,v)$ for a $4t\times4t$ array of labels, signs and directions as in Section~\ref{sec:array}, with $L(u,v)L(u,v)^{\top}=t(\|u\|^2+\|v\|^2)I_{8t}$. The amicable set of \cite[Table~5]{hk2000}, with $u=(a,b,c,f)$, and that of \cite[Table~6]{hk2000} of type $(7,\dots,7)$, with $u=(a,c,e,g)$, satisfy the hypotheses.
\end{proposition}

\begin{proof}
Number the block rows and block columns of the array by $0,\dots,7$. By inspection of \cite[Theorem~1]{hk2000}, block $(a,b)$ is $\pm A_k$, $\pm A_kR$ or $\pm A_k^{\top}R$ with an index $k$ that depends only on the bitwise sum $a\oplus b$, and the two matrices of each pair belong to values of $a\oplus b$ that differ only in the last bit. The four sets of indices in the statement belong to the four subgroups $U$ of index two of $(\{0,\dots,7\},\oplus)$ that do not contain $1$. Again by inspection, in each square of blocks on rows $2i,2i+1$ and columns $2j,2j+1$ the two diagonal blocks carry the same matrix in the same form, the other two carry its partner in the same form, and the four signs have product $-1$. Order the rows so that the blocks $a\in U$ come first, in increasing order, and row $x$ of block $a$ is followed $4t$ positions later by row $x$ of block $a\oplus1$. Order the columns in the same way. The blocks $(a,b)$ with $a\oplus b\in U$ carry the matrices in the $u_r$, and they now fill the two diagonal quadrants. Every $2\times2$ minor on rows $i,4t+i$ and columns $j,4t+j$ has the form \eqref{eq:cell}, where $\delta_{ij}$ is the product of the signs of the two diagonal blocks of its square. The hypotheses and the orthogonality for the two tables of \cite{hk2000} were checked by direct computation.
\end{proof}

Neither array has property (a), so neither applies to quadruples in which only $f_1,f_2,f_3$ have common reversal supports, such as those of Table~\ref{tab:seeds}. By Remark~\ref{rem:general} they give Hadamard matrices of orders $20m$ and $28m$ from every quadruple as in Theorem~\ref{thm:tripling}(a) in which all four sequences have common reversal supports. Williamson quadruples, whose sequences are symmetric, are the case in which every odd part vanishes. Whether coupled arrays of order $40$ or $56$ with property (a) exist is open.

With these arrays, the orders $8380=20\cdot419$, $4676=28\cdot167$, $7924=28\cdot283$ and $9716=28\cdot347$, all in Table~5 of \cite{eklo}, would follow from quadruples of lengths $419$, $167$, $283$ and $347$ with $P(t)=0$ for $t\ne0$ and common reversal supports for all four sequences. At $167$, $347$ and $419$ no multiplier compression with $d>1$ is admissible by Proposition~\ref{prop:sums}, and the twisted kind does not exist because $3\nmid p-1$. At $283$ the twisted compression with $d=1$ is admissible, with sums $(25,13,13,13)$ or $(7,19,19,19)$, and so is the untwisted one with $d=3$. Both leave $47$ correlation classes.

\section*{Statement on the use of AI}
Theorem~\ref{thm:tripling}, the array and border data, the search, the quadruples of Table~\ref{tab:seeds}, the inequivalence argument of Theorem~\ref{thm:classes} and the Lean proofs were produced via frontier large language models within a proprietary research harness developed by Black Lab Systems LLC. Section~\ref{sec:sums}, Proposition~\ref{prop:hk}, the independent verification programs of Section~\ref{sec:verification}(iv) and the drafting of this manuscript were done with Claude (Anthropic). All statements were checked by exact computation, and the author takes responsibility for the content.

\section*{Data availability}
The quadruples, the array and border data, both matrices of order $6852$, the verification programs of Section~\ref{sec:verification} and the Lean proofs accompany this preprint in its Zenodo record\zenodolink. The record also contains the arrays of orders $40$ and $56$ of Proposition~\ref{prop:hk} in the format of \texttt{array.json}, with a program that rebuilds them from the tables of \cite{hk2000}, checks them, and tests Remark~\ref{rem:general} on quadruples of lengths $7$, $9$ and $11$ in which all four sequences have common reversal supports.

\appendix
\section{Border data}\label{app:border}

\begin{table}[ht]
\centering
\caption{The matrices $K$, $E$, $F$ of Theorem~\ref{thm:tripling}(b), row by row.}\label{tab:border}
\small
\begin{tabular}{@{}rccc@{}}
\toprule
$i$ & $K$ & $E$ & $F$\\
\midrule
\bordertablebody
\bottomrule
\end{tabular}
\end{table}

\end{document}

%% file: tables.tex
\newcommand{\arraytablebody}{%
0 & \texttt{100032332211} & \texttt{300021223113} & \texttt{++++++++++++} & \texttt{+---+-++-+--} & \texttt{-+++-+--+-++} \\
1 & \texttt{010023213132} & \texttt{030021231312} & \texttt{+-+-++-+---+} & \texttt{+++---+-+++-} & \texttt{-+--+-++-+--} \\
2 & \texttt{001032312123} & \texttt{003012132321} & \texttt{+--+-+++-+--} & \texttt{+-++-++-----} & \texttt{--+-+-++-+--} \\
3 & \texttt{000131132223} & \texttt{000333221112} & \texttt{++--+++-+---} & \texttt{++-+-+-+-++-} & \texttt{---++-++-+--} \\
4 & \texttt{311220003132} & \texttt{322110003231} & \texttt{++-+---++--+} & \texttt{+-++---+++-+} & \texttt{++++++---+--} \\
5 & \texttt{133302001221} & \texttt{322201001133} & \texttt{++++-+----+-} & \texttt{+++++-++--++} & \texttt{----+++++-++} \\
6 & \texttt{133200201312} & \texttt{233100102321} & \texttt{+-+++---++--} & \texttt{++-++---+---} & \texttt{++++-++--+--} \\
7 & \texttt{232300021311} & \texttt{112200013233} & \texttt{+++---+--+-+} & \texttt{+-+-++-++-+-} & \texttt{----+-+-+-++} \\
8 & \texttt{311223213000} & \texttt{211332312000} & \texttt{+--++-+---++} & \texttt{+---------++} & \texttt{+++++-++--++} \\
9 & \texttt{223311120300} & \texttt{121233310200} & \texttt{+-+---+++-+-} & \texttt{+++-++---+-+} & \texttt{-----+------} \\
10 & \texttt{322113120030} & \texttt{233112130020} & \texttt{+----+--++++} & \texttt{+--++++-++++} & \texttt{+++++-+++--+} \\
11 & \texttt{222111330003} & \texttt{111323320002} & \texttt{++--+--+-++-} & \texttt{++---++++--+} & \texttt{-----+---+-+} \\
}
\newcommand{\bordertablebody}{%
0 & \texttt{--++-+++--+-} & \texttt{--+-++-+-+++} & \texttt{+-+-++-+----} \\
1 & \texttt{+--+-+-++--+} & \texttt{-+--+-++-+--} & \texttt{+--++-+-+---} \\
2 & \texttt{-+--++++---+} & \texttt{++---+-++++-} & \texttt{---+-+-----+} \\
3 & \texttt{-+++---+-+-+} & \texttt{+++----+---+} & \texttt{+-++-++--++-} \\
4 & \texttt{-+-+-++-++--} & \texttt{-+++-+++++-+} & \texttt{----++--+++-} \\
5 & \texttt{++---+-+-++-} & \texttt{+-+-+++++---} & \texttt{++-+-+-++-+-} \\
6 & \texttt{-+-++--++-+-} & \texttt{++-+++++--++} & \texttt{-+-+++++-+--} \\
7 & \texttt{++-+--+---++} & \texttt{-++++--++-+-} & \texttt{------++--+-} \\
8 & \texttt{+--++-++-+--} & \texttt{---+-+-+----} & \texttt{+----+++++-+} \\
9 & \texttt{+++---+++---} & \texttt{+--++--+++-+} & \texttt{--++---+++--} \\
10 & \texttt{++++++------} & \texttt{------+++-++} & \texttt{+--++--+-+++} \\
11 & \texttt{++++++++++++} & \texttt{+-++--++-++-} & \texttt{++-------+--} \\
}